\documentclass[a4paper,11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm} 
\usepackage{mathtools} 
\usepackage{stmaryrd} 
\SetSymbolFont{stmry}{bold}{U}{stmry}{m}{n}
\usepackage{pifont}
\usepackage{mathcomp} 
\usepackage{type1cm} 
\usepackage{bm} 
\usepackage{geometry} 

\usepackage{graphicx} 

\usepackage{framed} 
\usepackage[normalem]{ulem} 
\usepackage{cancel} 
\usepackage{enumitem} 

\usepackage{float} 
\usepackage[all]{xy} 

\usepackage{longtable} 

\usepackage[hidelinks,driverfallback=dvipdfmx]{hyperref} 
 
\usepackage{arydshln}

\numberwithin{equation}{section}

\allowdisplaybreaks[2] 

\DeclareMathOperator{\ord}{ord}

\newcommand{\Z}{\mathbb{Z}} 
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\R}{\mathbb{R}} 
\newcommand{\C}{\mathbb{C}}

\renewcommand{\P}{\mathfrak{P}}

\newcommand{\Llr}{\Longleftrightarrow} 
 
\newcommand{\Lr}{\Longrightarrow}

\renewcommand{\phi}{\varphi}

\renewcommand{\O}{\mathcal{O}}

\newtheorem{Theorem}{Theorem}[section] 
\newtheorem{Proposition}[Theorem]{Proposition} 
\newtheorem{Lemma}[Theorem]{Lemma}

\newtheorem{Fact}[Theorem]{Fact} 
\theoremstyle{definition}

\newtheorem*{aiusestatement}{AI use statement}
\theoremstyle{plain}

\title{Hilbert's tenth problem over $\Z^{\mathrm{tr}}$}
\author{Masao Okazaki}
\date{}
\subjclass[2020]{Primary 11U05}
\keywords{Hilbert's tenth problem, totally real algebraic integers, Diophantine interpretation, undecidability}
\hypersetup{pdftitle={Hilbert's tenth problem over Ztr},pdfauthor={Masao Okazaki}}

\begin{document}
\begin{abstract}
We prove that Hilbert's tenth problem over the ring of all totally real algebraic integers is undecidable even for a single polynomial of total degree four with integer coefficients.
\end{abstract}
\maketitle

\section{Introduction}

Let $R=\Z^{\mathrm{tr}}$ be the ring of all algebraic integers in $\C$
whose conjugates over $\Q$ are real.
Hilbert's tenth problem over $R$ asks whether there is an algorithm
which decides if a given polynomial with integer coefficients has a zero
in $R$. The number of variables is arbitrary. The algorithm must stop
on every input.

Koenigsmann \cite[Theorem~2.14]{Koe} gives a proof of Julia Robinson's
theorem on the undecidability of the first-order theory of $R$.
There one can also use negation and universal quantifiers.
In 2013 Koenigsmann listed Hilbert's tenth problem over $R$ as open
\cite[\S5.3]{Koe}.
Bhargava and Burungale \cite[Corollary~1.1(3)]{BB} proved undecidability
for all subrings containing $1$ of a fixed number field with a real embedding.
No number field contains $R$. Indeed, $R$ contains $\sqrt p$ for every
prime $p$, whereas a number field has only finitely many subfields.

We give a negative answer to Hilbert's tenth problem over $R$.
We use the following terminology.
\begin{itemize}
\item A set $S\subseteq\Z_{>0}$ is \emph{computably enumerable} if
some algorithm stops on input $a$ exactly when $a\in S$.
\item A computably enumerable set $T$ is \emph{complete} if every computably enumerable
set $S\subseteq\Z_{>0}$ admits a many-one reduction to $T$.
This means that an algorithm computes $g(a)$ for every $a\in\Z_{>0}$
with $a\in S\Llr g(a)\in T$.
\end{itemize}
We encode polynomials by positive integers. We record the number of
variables, the coefficients and the exponent vectors. We use a coding
for which encoding, recognition of valid codes and decoding are effective.

\begin{Theorem}\label{hilbert}
Hilbert's tenth problem over $R$ is undecidable.
The set of integer polynomials of total degree at most four having a zero
in $R$ is complete. The same holds for total degree exactly four.
\end{Theorem}

We prove Theorem~\ref{hilbert} by representing integers by pairs in $R^2$.
For a positive integer $k$, we call $S\subseteq R^k$ \emph{Diophantine}
if there are polynomials $F_1,\ldots,F_m$ with integer coefficients such that
\[
 \bm{x}\in S
 \quad\Llr\quad
 \exists\bm{y}\in R^n,\quad
 F_1(\bm{x},\bm{y})=\cdots=F_m(\bm{x},\bm{y})=0.
\]
Here $m\ge1$, $n\ge0$ and the polynomials are fixed.

\begin{Theorem}\label{pairs}
There are a Diophantine set $D\subseteq R^2$ and a surjection $Z:D\to\Z$
such that the following relations on $D$ are Diophantine.
\[
 \begin{gathered}
 Z(A)=0,\qquad Z(A)=1,\qquad Z(A)=Z(B),\qquad Z(A)<Z(B),\\
 Z(A)+Z(B)=Z(C),\qquad Z(A)Z(B)=Z(C).
 \end{gathered}
\]
All conjugates of both entries of each pair lie in $(-2,2)$.
\end{Theorem}

We prove Theorem~\ref{pairs} in Section~\ref{represent} using two propositions.
Sections~\ref{orders}--\ref{units} prove these propositions.
In Section~\ref{equations} we deduce Theorem~\ref{hilbert}.

\section{Representing integers}\label{represent}

We prove Theorem~\ref{pairs}. For each pair $(c,c')$ we will count
the negative conjugates of $c$. The signs of the corresponding conjugates
of $c'$ will tell us whether to add or subtract $1$.
We need to choose the pairs and to test the sign of such a sum.
To \emph{test} a condition means to give a fixed system of equations
over $R$ with integer coefficients which has a solution exactly when
the condition holds.

\subsection{Two results used in the proof}
For a totally real number field $K$, write $\O_K$ for its ring of integers
and $\Sigma_K$ for the set of its embeddings into $\R$.
Every finite list of elements of $R$ generates such a field.
Indeed, every embedding sends all the generators into $\R$.
For $x\in\R\setminus\{0\}$ put $\operatorname{sgn}(x)=x/|x|$.

Let $\zeta$ be a root of unity. We call the order of $\zeta$ the
\emph{order} of $c=\zeta+\zeta^{-1}$. Indeed, the two roots of
$X^2-cX+1$ are inverse to each other and have the same order.
We call $c$ \emph{selected} if its order is $p^a$ for some prime
$p>3$ and some integer $a\ge1$. We call $p$ the prime of $c$.

\begin{Proposition}\label{choice}
The set of selected elements of $R$ is Diophantine.
The following conditions on selected elements are also Diophantine.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each fixed prime $\ell$, both conditions $p=\ell$ and $p\ne\ell$
are Diophantine in $c$, where $p$ is the prime of $c$.
\item The primes of $c$ and $c'$ are distinct.
\item The orders of $c$ and $c'$ are equal.
\end{enumerate}
\end{Proposition}

The next result tests a sum even when the number of conjugates varies.
\begin{Proposition}\label{sum}
Fix $l\ge1$ and a function $f:\{-1,1\}^l\to\Z$.
Let $c_1,\ldots,c_l\in R$ be nonzero and let $K=\Q(c_1,\ldots,c_l)$.
Assume that $5$ and $7$ are unramified in $K$.
For $\sigma\in\Sigma_K$ put
\[
 f_\sigma=f(\operatorname{sgn}(\sigma(c_1)),\ldots,
             \operatorname{sgn}(\sigma(c_l))).
\]
From the table of $f$ we can construct a finite system of equations
with integer coefficients. For every input as above it has a solution
in $R$ if and only if $\sum_{\sigma\in\Sigma_K}f_\sigma>0$.
\end{Proposition}
Only $l$ and the $2^l$ values of $f$ are used to write the equations.
We prove Propositions~\ref{choice} and \ref{sum} in Sections~\ref{orders}
and \ref{signs}, respectively. We can impose finitely many Diophantine
conditions together by taking new auxiliary variables for each one.

\subsection{Conjugates of the entries}
For $n\ge1$ put $\zeta_n=\exp(2\pi\sqrt{-1}/n)$.
Let $\Phi_n$ be the $n$th cyclotomic polynomial and
$\varphi(n)=\deg\Phi_n$. We recall the elementary cyclotomic facts
we use. The primitive $n$th roots are the $\zeta_n^j$ with $(j,n)=1$.
They are all conjugate over $\Q$.

Indeed, let $f$ be the minimal polynomial of one primitive root $\zeta$.
For a prime $p\nmid n$, let $g$ be that of $\zeta^p$.
Then $f\mid g(X^p)$ in $\Z[X]$.
Modulo $p$ we have $g(X^p)=g(X)^p$.
Thus the reductions of $f$ and $g$ have a common factor of positive degree.
If $f\ne g$, then $fg\mid X^n-1$. This is impossible since
$X^n-1$ has no repeated root modulo $p$.
Therefore $f=g$. Applying this to the prime factors of each positive
$j$ coprime to $n$ gives the assertion.

For $n>2$, put $K_n=\Q(\zeta_n)\cap\R$.
If $c=\zeta+\zeta^{-1}$ has order $n$, then
\begin{equation}\label{images}
 \Q(c)=K_n,\qquad
 \{\sigma(c):\sigma\in\Sigma_{K_n}\}
 =\{2\cos(2\pi j/n):1\le j<n/2,\ (j,n)=1\}.
\end{equation}
Indeed, $\zeta$ is nonreal and satisfies $X^2-cX+1=0$.
Therefore $\Q(c)$ has index two in $\Q(\zeta_n)$ and equals $K_n$.
The inverse roots give the same sum. The remaining values in
\eqref{images} are distinct since cosine is strictly decreasing on $(0,\pi)$.
Thus each value occurs once, and $[K_n:\Q]=\varphi(n)/2$.

\subsection{The pairs and their values}
Take two selected entries $c,c'$ of the same order $N=p^a$ with $p>7$.
These conditions are Diophantine by Proposition~\ref{choice}.
Indeed, it suffices to impose equality of the orders and to exclude
the primes $5$ and $7$.
We call $N$ the order of $A=(c,c')$ and $p$ its prime.
By \eqref{images} we have $K:=\Q(c)=\Q(c')=K_N$.
Every conjugate of either entry is in $(-2,2)$ and is nonzero,
since $N$ is odd.

For $\sigma\in\Sigma_K$ put
\begin{equation}\label{value}
 w_\sigma=-\operatorname{sgn}(\sigma(c')),\qquad
 Z(A)=\sum_{\substack{\sigma\in\Sigma_K\\ \sigma(c)<0}}w_\sigma .
\end{equation}
Thus $Z(A)$ counts the negative conjugates of $c$ with weights of either sign.
Let $D$ be the set of pairs above which also satisfy
\begin{equation}\label{mass}
 \sum_{\sigma\in\Sigma_K}w_\sigma=1 .
\end{equation}
The condition \eqref{mass} will allow us to add the values of two pairs.

For example, put $c=2\cos(2\pi/11)$ and $c'=2\cos(8\pi/11)$.
By \eqref{images} the five embeddings $\sigma_j$ multiply
both angles by $j$ for $1\le j\le5$.
The signs are as follows.
\[
\begin{array}{c|rrrrr}
 j&1&2&3&4&5\\ \hline
 \operatorname{sgn}(\sigma_j(c)) &1&1&-1&-1&-1\\
 w_{\sigma_j}&1&1&-1&1&-1
\end{array}
\]
The second row of signs sums to $1$. Only its last three entries
occur in \eqref{value}. Hence the pair represents $-1+1-1=-1$.

\medskip
\noindent\textbf{Why $D$ is Diophantine.}
We check the unramifiedness required in Proposition~\ref{sum}
for any finite list of such pairs.
Let $M$ be the product of their orders.
The field generated by the entries lies in $\Q(\zeta_M)$.
Since $(M,35)=1$, $X^M-1$ has no repeated root modulo $5$ or $7$.
Hence the discriminant of its factor $\Phi_M$ is prime to $35$.
The field discriminant divides the discriminant of this polynomial.
Thus $5$ and $7$ are unramified in $\Q(\zeta_M)$.
They are also unramified in every subfield, by multiplicativity
of ramification indices.

We show that it suffices to test whether the left hand side of \eqref{mass} is positive.

For a positive odd integer $d$, consider $\cos(2\pi j/d)$ for
$1\le j<d/2$. There are $\lfloor d/2\rfloor$ terms, of which
$\lfloor d/4\rfloor$ are positive. None is zero.
Thus the number of negative terms minus the number of positive terms is
\[
 b(d)=\lfloor d/2\rfloor-2\lfloor d/4\rfloor
 =\begin{cases}
 0&\text{if }d\equiv1\pmod4,\\
 1&\text{if }d\equiv3\pmod4.
 \end{cases}
\]
To get the conjugates in \eqref{images} for $d=N$, we must omit $j=pk$.
The omitted cosines are exactly $\cos(2\pi k/(N/p))$ for $1\le k<N/(2p)$.
Hence
\[
 \sum_{\sigma\in\Sigma_K}w_\sigma=b(N)-b(N/p)\in\{-1,0,1\}.
\]
Apply Proposition~\ref{sum} to $c'$ with $f(e)=-e$.
Since $K=\Q(c')$, this tests precisely \eqref{mass}.
Thus $D$ is Diophantine.

\subsection{Every integer occurs at arbitrarily large primes}
We will need to change the prime of a pair while keeping its value.
The following fact allows us to do this.

\begin{Fact}[Dirichlet, {\cite[p.~1]{Dir}}]\label{dir}
Let $a,b$ be coprime positive integers.
Then $a+bk$ is prime for infinitely many integers $k\ge0$.
\end{Fact}

\begin{Lemma}\label{onto}
For each $z\in\Z$ and each $H>0$, there is a pair $A\in D$
of prime order $p>H$ with $Z(A)=z$.
\end{Lemma}

\begin{proof}
Write $z=\varepsilon h$ with $h\in\Z_{>0}$ and
$\varepsilon\in\{-1,0,1\}$. For $z=0$ take $h=1$.
We will divide the indices with $\sigma(c)<0$ into $h$ blocks.
Each block will give $\varepsilon$.

For $m\in\Z_{>0}$ put
\[
 L=4m+\varepsilon,\qquad p=4hL-1.
\]
As $m$ increases from $1$, the first term for $p$ is
$4h(4+\varepsilon)-1$ and the difference is $16h$.
The first term is odd and is $-1$ modulo $h$.
Thus it is coprime to $16h$. Hence Fact~\ref{dir} gives an $m$ such that $p$ is prime
and $p>\max\{H,7\}$. Put
\[
 c=2\cos(2\pi/p),\qquad c'=2\cos(2\pi\cdot4h/p).
\]
Both entries have order $p$ since $4hL=p+1$.
Moreover $p\equiv3\pmod4$, so $b(p)-b(1)=1$.
Hence $A=(c,c')\in D$.

By \eqref{images}, for $1\le j<p/2$ the embeddings of $K_p$ are given by
\[
 \sigma_j(c)=2\cos(2\pi j/p),\qquad
 \sigma_j(c')=2\cos(2\pi\cdot4hj/p).
\]
Since $p=4hL-1$, we have
\[
 \sigma_j(c)<0\quad\Llr\quad p/4<j<p/2
 \quad\Llr\quad hL\le j<2hL.
\]
There are $hL$ such indices. Split them into $h$ consecutive blocks
of length $L$. In each block write $j=qL+t$ with $0\le t<L$.
Since $4h=(p+1)/L$, we get
\[
 \frac{4hj}{p}=q+\frac{t+j/p}{L},\qquad 0<\frac{t+j/p}{L}<1.
\]
Therefore
\begin{align*}
 w_{\sigma_j}=1
 &\Llr L<4t+4j/p<3L &&\text{by the sign of }\sigma_j(c')\\
 &\Llr L\le4t+1<3L &&\text{since }1<4j/p<2\\
 &\Llr m\le t<3m+\varepsilon &&\text{since }L=4m+\varepsilon.
\end{align*}
For the last line, the two endpoints for the integer $t$ are
\[
 \left\lceil\frac{L-1}{4}\right\rceil=m,\qquad
 \left\lceil\frac{3L-1}{4}\right\rceil=3m+\varepsilon .
\]
In each block $t$ takes each value once. Thus there are
$2m+\varepsilon$ positive weights and $L-(2m+\varepsilon)$ negative ones.
Hence
\[
 Z(A)=h\big(2(2m+\varepsilon)-L\big)=h\varepsilon=z.
\]
\end{proof}

\subsection{Addition and multiplication}
\begin{proof}[Proof of Theorem~\ref{pairs}]
We have proved that $D$ is Diophantine. Lemma~\ref{onto} gives
surjectivity. It remains to give the equations for the six relations.
We first work at distinct primes. The test for equality in this case
will allow us to change primes in all six tests.

\medskip
\noindent\textbf{Step 1. Independent choices of embeddings.}
Take $A_i=(c_i,c_i')\in D$ for $1\le i\le l$.
Assume that their primes are distinct. This will let us choose the
embeddings of their fields independently.
Proposition~\ref{choice}(2) gives equations for this condition.
Put $L_i=\Q(c_i)$ and let $K=L_1\cdots L_l$ be the field generated by them.
The restriction map
\begin{equation}\label{independent}
 \Sigma_K\longrightarrow \prod_{i=1}^l\Sigma_{L_i},\qquad
 \sigma\longmapsto(\sigma|_{L_i})_{i=1}^l
\end{equation}
is bijective. Indeed, it is injective since the $L_i$ generate $K$.
\newpage
We show that \eqref{independent} is surjective.
Let $N_i$ be the order of $c_i$. By \eqref{images}, $L_i=K_{N_i}$.
Thus each given $\sigma_i\in\Sigma_{L_i}$ extends to $\zeta_{N_i}\mapsto\zeta_{N_i}^{a_i}$ with $(a_i,N_i)=1$.
The $N_i$ are pairwise coprime. By the Chinese remainder theorem
choose $a\equiv a_i\pmod{N_i}$ for every $i$.
Put $M=\prod_{i=1}^l N_i$. Then $(a,M)=1$ and
$\zeta_{N_i}=\zeta_M^{M/N_i}$.
Thus the automorphism $\zeta_M\mapsto\zeta_M^a$ restricts to all
the given $\sigma_i$. This proves surjectivity.

\medskip
\noindent\textbf{Step 2. Addition and multiplication.}
For $1\le i\le l$ and $\sigma\in\Sigma_{L_i}$ put
\[
 e_{i,\sigma}=\frac{1-\operatorname{sgn}(\sigma(c_i))}{2},\qquad
 w_{i,\sigma}=-\operatorname{sgn}(\sigma(c_i')).
\]
Then $e_{i,\sigma}$ is $1$ for $\sigma(c_i)<0$ and $0$ otherwise.
By \eqref{value} and \eqref{mass},
\[
 \sum_{\sigma\in\Sigma_{L_i}}e_{i,\sigma}w_{i,\sigma}=Z(A_i),
 \qquad \sum_{\sigma\in\Sigma_{L_i}}w_{i,\sigma}=1.
\]

For $l=2$, let $\sigma$ and $\tau$ run over $\Sigma_{L_1}$ and $\Sigma_{L_2}$, respectively. Then
\begin{align*}
 Z(A_1)+Z(A_2)
 &=Z(A_1)\sum_\tau w_{2,\tau}+Z(A_2)\sum_\sigma w_{1,\sigma}
 &&\text{by \eqref{mass}}\\
 &=\sum_{\sigma,\tau}(e_{1,\sigma}+e_{2,\tau})w_{1,\sigma}w_{2,\tau}
 &&\text{by \eqref{value}},\\
 Z(A_1)Z(A_2)
 &=\sum_{\sigma,\tau}e_{1,\sigma}e_{2,\tau}w_{1,\sigma}w_{2,\tau}
 &&\text{by \eqref{value}.}
\end{align*}
Thus the sum and the product use the same weights.
This is why we required the sum of the weights in \eqref{mass} to be $1$.

We now treat all six relations together.
Let $P\in\Z[X_1,\ldots,X_l]$ have degree at most one in each variable.
Fix all variables except $X_i$ at integers.
Then $P$ has the form $aX_i+b$ with $a,b\in\Z$. We have
\begin{align*}
 \sum_{\sigma\in\Sigma_{L_i}}(ae_{i,\sigma}+b)w_{i,\sigma}
 &=a\sum_{\sigma\in\Sigma_{L_i}} e_{i,\sigma}w_{i,\sigma}
  +b\sum_{\sigma\in\Sigma_{L_i}}w_{i,\sigma}\\
 &=aZ(A_i)+b &&\text{by \eqref{value} and \eqref{mass}.}
\end{align*}
Apply this identity first to $X_1$. Then
\[
 P(Z(A_1),\ldots,Z(A_l))=
 \sum_{\sigma_1\in\Sigma_{L_1}}w_{1,\sigma_1}
 P(e_{1,\sigma_1},Z(A_2),\ldots,Z(A_l)).
\]
Each $e_{i,\sigma}$ is an integer. Hence we can repeat this for $X_2,\ldots,X_l$. Thus
\begin{equation}\label{multi}
 P(Z(A_1),\ldots,Z(A_l))=
 \sum_{(\sigma_i)\in\prod_{i=1}^l\Sigma_{L_i}}
 P(e_{1,\sigma_1},\ldots,e_{l,\sigma_l})\prod_{i=1}^l w_{i,\sigma_i}.
\end{equation}
We now give the table for Proposition~\ref{sum}.
For a list of signs $(s_1,t_1,\ldots,s_l,t_l)$ put
\[
 f(s_1,t_1,\ldots,s_l,t_l)
 =P\left(\frac{1-s_1}{2},\ldots,\frac{1-s_l}{2}\right)
 \prod_{i=1}^l(-t_i).
\]
Indeed, take $s_i,t_i$ to be the signs of $\sigma_i(c_i),\sigma_i(c_i')$.
Then the table gives the summand of \eqref{multi}.
By \eqref{independent} the sum is over all embeddings of $K$.
The $2l$ entries generate $K$ and are nonzero. We checked that $5,7$
are unramified in $K$ when proving that $D$ is Diophantine.
Thus Proposition~\ref{sum} tests $P(Z(A_1),\ldots,Z(A_l))>0$.

For an integer $v$ we have $v=0$ if and only if $1+v>0$ and $1-v>0$.
Hence we can test vanishing using $1+P$ and $1-P$.
In particular, $P=X_2-X_1$ gives a test for equality at distinct primes.

\newpage
\noindent\textbf{Step 3. Removing the restriction on the primes.}
Now let $A_1,\ldots,A_l$ be arbitrary, possibly with repetitions.
Ask for $B_1,\ldots,B_l\in D$ satisfying the following conditions.
\begin{itemize}
\item The primes of the $B_i$ are pairwise distinct.
\item For each $i$, the primes of $A_i$ and $B_i$ are distinct
and $Z(A_i)=Z(B_i)$.
\end{itemize}
All these conditions are available by Steps~1 and 2.
In particular, each equality test uses only two pairs at distinct primes.
Such $B_i$ exist by Lemma~\ref{onto}. Indeed, choose them one at a time
at primes larger than all the primes already used.
Testing $P$ on these $B_i$ now gives the required test on the $A_i$.

Finally use the following polynomials, with $X_i$ evaluated at $Z(A_i)$.
\[
\begin{array}{c|l}
 \text{test}&P\\ \hline
 P=0 & X_1,\quad X_1-1,\quad X_2-X_1,\quad
 X_1+X_2-X_3,\quad X_1X_2-X_3\\
 P>0 & X_2-X_1
\end{array}
\]
Each variable has degree at most one, even in the polynomial for
multiplication. Repeated inputs are allowed by Step~3.
This proves all the assertions.
\end{proof}

\section{Prime power orders}\label{orders}

We prove Proposition~\ref{choice}.
For any $c\in R$ put $\delta_c=2-c$.
When $c=\zeta+\zeta^{-1}$ with $\zeta$ a root of unity, we will recover information about the order
of $\zeta$ from
\[
 \delta_c=2-c=(1-\zeta)(1-\zeta^{-1}).
\]
In particular, for orders greater than two, the order is a prime power
exactly when $\delta_c$ is a nonunit. The main task is to express this
last condition by equations.

For two roots of unity $\zeta,\eta$, Springer \cite[(5)--(7) and Theorem~4.7]{Spr}
uses the conditions that $1-\zeta$ is a nonunit and that
$1-\zeta$ and $1-\eta$ differ by a unit factor.
The nonunit condition in (5) of \cite{Spr} uses negation.
Under either extra assumption (I) or (II) of \cite[Theorem~4.7]{Spr},
formula (7) there uses only equations, conjunction, disjunction and
existential quantifiers.
If its parameter has prime power order $m>1$, it defines the primitive
$m$th roots of unity. We use $\delta_c$ to test for prime power order
in $R$ without a parameter of known order.

\newpage
\subsection{Inequalities and divisibility}\label{basics}
For a totally real number field $K$ we have $K\cap R=\O_K$.
If $L/K$ is a finite extension and $L$ is totally real, each
$\sigma\in\Sigma_K$ has exactly $[L:K]$ extensions to $L$.
Hence we can check a condition on all conjugates of an element of $K$
in either field.

For $a\in R$ we write $a\gg0$ if every conjugate of $a$ is positive.
Also, $a$ is a square in $R$ if and only if every conjugate is nonnegative.
Indeed, a square has this property. Conversely, take $z$ with $z^2=a$.
Then $z$ is integral by transitivity of integrality.
Every conjugate of $z$ is a square root of a nonnegative real number.
Thus $z\in R$.

We first express a condition at all embeddings by one equation.
The positive entry in the next lemma can depend on the embedding.

\begin{Lemma}\label{positive}
Let $l\ge1$, let $a_1,\ldots,a_l\in R$, and put $K=\Q(a_1,\ldots,a_l)$.
Then the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each $\sigma\in\Sigma_K$, some $i$ satisfies $\sigma(a_i)>0$.
\item There are $y_1,\ldots,y_l,z\in R$ such that
$\sum_{i=1}^l a_i y_i^2=1+z^2$.
\end{enumerate}
In particular, $a\gg0$ is Diophantine.
\end{Lemma}

\begin{proof}
Assume (2). Extend $\sigma$ to the field generated over $K$ by a solution.
The right hand side is positive. Hence at least one $\sigma(a_i)$ is positive.

Conversely, assume (1). We want the positive terms to dominate at each embedding.
Take an integer $M>\max_{\sigma\in\Sigma_K,\,1\le i\le l}|\sigma(a_i)|$.
For $k\ge1$ put $y_i=(M+a_i)^k$. Then
\[
 \frac{1}{M^{2k}}\sigma\Big(\sum_{i=1}^l a_i y_i^2\Big)
 =\sum_{i=1}^l \sigma(a_i)\left(1+\frac{\sigma(a_i)}M\right)^{2k}.
\]
Each positive term tends to infinity. Each negative term tends to zero
since its base lies in $(0,1)$. Thus the sum tends to infinity by (1).
Since $\Sigma_K$ is finite, one $k$ gives $\sum_{i=1}^l a_i y_i^2-1\gg0$.
By the square criterion above, we can take a square root $z$ in $R$.
This gives (2). Taking $l=1$ proves the last assertion.
\end{proof}

\noindent\textbf{Divisibility.}
For $a,b\in R$ we write $a\sim b$ if $a=ub$ for a unit $u$ of $R$.
We use the following equations. In each row we ask for a solution in $R$.
\[
\begin{array}{ll}
 \text{condition}&\text{equations}\\ \hline
 a\text{ is a unit}&ax=1\\
 a\mid b&ax=b\\
 (a,b)=1&ax+by=1\\
 a\sim b&a=ub,\quad uv=1
\end{array}
\]
In particular, $(a,b)=1$ means that $a$ and $b$ generate the unit ideal.
For rational integers this agrees with the usual coprimality condition.

For $a,b\in\O_K$ we can check all four conditions in $\O_K$.
For divisibility this follows from $K\cap R=\O_K$ when $a\ne0$.
The case $a=0$ is immediate. The unit condition is $a\mid1$,
and association is mutual divisibility.
For coprimality, suppose a prime ideal of $\O_K$ divides both $a$ and $b$.
A prime above it in the field of any proposed solution still divides
both elements. Thus $ax+by=1$ is impossible.
If no such prime ideal exists, $a\O_K+b\O_K=\O_K$.

We will use two consequences for $m,n\in\Z_{>0}$.
\begin{itemize}
\item $a^m\sim b^m$ implies $a\sim b$.
If $ab\ne0$, both $a/b$ and $b/a$ are integral since their $m$th powers
are integral. If $ab=0$, both elements are zero.
\item $(a^m,b^n)=1$ if and only if $(a,b)=1$.
Indeed, the two pairs have the same common prime ideal divisors
in a number field containing $a,b$.
\end{itemize}

\newpage
\subsection{Two unit conditions}
We use the following result here and in Section~\ref{signs}.
We prove it in Section~\ref{units}.
For a finite extension $L/K$ of number fields, write $N_{L/K}$ for its norm.

\begin{Proposition}\label{two}
Let $K$ be a totally real number field.
For each $\sigma\in\Sigma_K$ let $B_\sigma>0$. Assume that
$\prod_{\sigma\in\Sigma_K} B_\sigma>1$.
We can choose $w\in R$ with
\begin{equation}\label{bound}
 |\tau(w)|<2B_{\tau|_K}\qquad(\tau\in\Sigma_{K(w)})
\end{equation}
in each of the following two ways.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item We can require $w$ to be a unit.
\item Suppose $B_\sigma=\sigma(a)$ for all $\sigma\in\Sigma_K$,
where $a\in\O_K$ and $(a,3)=1$. We can require $7a-81w$ to be a unit.
\end{enumerate}
\end{Proposition}

We use (1) in the proof of Proposition~\ref{sum}.
To see the point of (2), let $a\gg0$ be a unit.
If $w$ satisfies \eqref{bound} with $B_\sigma=\sigma(a)$,
then $t=w/a$ belongs to $R$ and has all its conjugates in $(-2,2)$.
We show that $7-81t$ cannot be a unit.
Thus the condition that $7a-81w$ be a unit will exclude precisely
the case $a\in R^\times$ among the $a\gg0$ coprime to $3$.

\subsection{Detecting nonunits}
For every $c\in R$ we have
\begin{equation}\label{trace}
 4-c^2\text{ is a square in }R
 \quad\Llr\quad c=\zeta+\zeta^{-1}\text{ for some root of unity }\zeta.
\end{equation}
Indeed, the square criterion in Section~\ref{basics} gives
$|\sigma(c)|\le2$ at every embedding.
Hence each root $\zeta$ of $X^2-cX+1$ is integral and all its conjugates
have absolute value $1$.
Put $d=[\Q(\zeta):\Q]$. The minimal polynomial of each positive power
of $\zeta$ has degree at most $d$.
Its coefficients are integers of absolute value at most $2^d$,
by the elementary symmetric functions of its roots.
Hence there are only finitely many such polynomials and roots.
Two powers of $\zeta$ agree. Thus $\zeta$ is a root of unity.
Conversely, all conjugates of $\zeta+\zeta^{-1}$ lie in $[-2,2]$.
This proves \eqref{trace} by the same square criterion.

We now use the following result on Lucas numbers.
\begin{Fact}[Bilu--Hanrot--Voutier, {\cite[\S1, (1), Remark~1.1 and Theorem~1.4]{BHV}}]
\label{bhv}
Let $\alpha,\beta$ be algebraic integers.
Assume that $\alpha+\beta$ and $\alpha\beta$ are nonzero coprime rational
integers and that $\alpha/\beta$ is not a root of unity.
Put
\[
 U_j=\frac{\alpha^j-\beta^j}{\alpha-\beta}\quad(j\ge1).
\]
For $n>30$, there is a prime dividing $U_n$ which does not divide
$(\alpha-\beta)^2 U_1\cdots U_{n-1}$.
\end{Fact}

Here $U_j\in\Z$ since $U_1=1$, $U_2=\alpha+\beta$ and
$U_{j+2}=(\alpha+\beta)U_{j+1}-\alpha\beta U_j$.
Such a prime is called a primitive divisor.
The hypotheses in Fact~\ref{bhv} define a Lucas pair $(\alpha,\beta)$.
We have stated only the Lucas case of \cite[Theorem~1.4]{BHV}.
Indeed, in the more general hypothesis of that theorem,
$(\alpha+\beta)^2$ takes the place of $\alpha+\beta$.
Our hypotheses imply this condition.
By \cite[Remark~1.1]{BHV}, for a Lucas pair and $n\ne2$ the primitive
divisors in the two formulations agree.

\newpage
\begin{Lemma}\label{exclude}
If $t\in R$ has order $n>2$, then $7-81t$ is a nonunit.
\end{Lemma}
\begin{proof}
Write $t=\zeta+\zeta^{-1}$ with $\zeta$ a primitive $n$th root of unity.

\smallskip
\noindent\textbf{Case 1. $n\le30$.}
By \eqref{images}, $\Q(t)=K_n$ and $[K_n:\Q]=\varphi(n)/2$. Thus
\[
 N_{K_n/\Q}(7-81t)
 =\prod_{\sigma\in\Sigma_{K_n}}(7-81\sigma(t))
 \equiv 7^{\varphi(n)/2}\pmod{81}.
\]
Indeed, all other terms in the expansion are multiples of $81$ in
$\O_{K_n}$ and the norm is in $\Z$.
Since $7^9\equiv55$ and $7^{27}\equiv1\pmod{81}$, the order of $7$
modulo $81$ is $27$. Thus $1\le\varphi(n)/2\le15$ excludes $1$
as the norm. Also $7\equiv1\pmod3$ excludes $-1$.
Hence $7-81t$ is a nonunit by the norm criterion and Section~\ref{basics}.

\smallskip
\noindent\textbf{Case 2. $n>30$.}
Take the roots $\alpha,\beta$ of $X^2-13X+81$.
Then $\alpha+\beta=13$ and $\alpha\beta=81$ are coprime.
Also $\alpha^2+\beta^2=13^2-2\cdot81=7$.
Hence $\alpha/\beta+\beta/\alpha=7/81$ is not integral.
Thus $\alpha/\beta$ is not a root of unity.

By Fact~\ref{bhv}, $U_n$ has a primitive divisor $p$.
Put $L=\Q(\alpha,\beta,\zeta)$. Take a prime ideal $\P$ of $\O_L$
above $p$. Thus $\P\cap\Z=p\Z$.
Factoring $\alpha^n-\beta^n$ gives
\[
 U_n=\frac{\alpha^n-\beta^n}{\alpha-\beta}
     =\prod_{\substack{\xi^n=1\\ \xi\ne1}}(\alpha-\beta\xi)\in\P .
\]
All the factors belong to $\O_L$. Since $\P$ is prime,
$\alpha-\beta\xi\in\P$ for some $\xi$ in this product.

We show that $\xi$ is a primitive $n$th root.
Let $j$ be its order. Then $j\mid n$ and $j>1$.
The same factor occurs in
\[
 U_j=\prod_{\substack{\eta^j=1\\ \eta\ne1}}(\alpha-\beta\eta).
\]
Hence $U_j\in\P\cap\Z=p\Z$. Since $p$ is a primitive divisor of
$U_n$, we cannot have $j<n$. Thus $j=n$.

Now
\begin{align*}
 7-81(\xi+\xi^{-1})
 &=\alpha^2+\beta^2-\alpha\beta(\xi+\xi^{-1})
 &&\text{by the choice of }\alpha,\beta\\
 &=(\alpha-\beta\xi)(\alpha-\beta\xi^{-1})\in\P
 &&\text{since }\alpha-\beta\xi\in\P .
\end{align*}
The left hand side is a conjugate of $7-81t$ by \eqref{images}.
If $7-81t$ were a unit in $R$, the inverse of this conjugate would
be an algebraic integer in $L$. Then $1\in\P$, a contradiction.
\end{proof}

\begin{Proposition}\label{nonunit}
Let $a\in R$ satisfy $a\gg0$ and $(a,3)=1$. Then
\[
 a\text{ is a nonunit}
 \quad\Llr\quad
 \exists w\in R,\quad 4a^2-w^2\gg0,\quad 7a-81w\text{ is a unit}.
\]
\end{Proposition}
\begin{proof}
Suppose $a$ is a nonunit. Take $K=\Q(a)$ and $B_\sigma=\sigma(a)$.
Then $\prod_{\sigma\in\Sigma_K}B_\sigma=N_{K/\Q}(a)>1$ by the unit
criterion in $\O_K$. Proposition~\ref{two}(2) gives $w$ as required.

Conversely, suppose such a $w$ exists and $a$ is a unit.
Then $t=w/a\in R$ and $4-t^2\gg0$.
Thus $t$ has order greater than two by \eqref{trace}.
But $7-81t=(7a-81w)/a$ is a unit. This contradicts Lemma~\ref{exclude}.
\end{proof}

\newpage
\subsection{The three tests}
We claim that $c\in R$ is selected if and only if
\begin{equation}\label{selection}
 4-c^2\text{ is a square in }R,\qquad
 (\delta_c,6)=1,\qquad \delta_c\text{ is a nonunit}.
\end{equation}
The first two conditions exclude $c=\pm2$.
Hence all conjugates of $c$ lie in $(-2,2)$ by \eqref{trace}.
In particular $\delta_c\gg0$ and $(\delta_c,3)=1$.
Thus \eqref{selection} is Diophantine by Proposition~\ref{nonunit}
and Lemma~\ref{positive}.

\begin{Lemma}\label{prime}
Condition \eqref{selection} holds exactly when $c$ has order $p^j$
with $p>3$ prime and $j\ge1$. In this case
\begin{equation}\label{power}
 \delta_c^{p^{j-1}(p-1)/2}\sim p.
\end{equation}
\end{Lemma}
\begin{proof}
Let $c=\zeta+\zeta^{-1}$ have order $n>2$. We first show that
\[
 \delta_c^{\varphi(n)/2}\sim\Phi_n(1).
\]
Indeed, $\delta_c=(1-\zeta)(1-\zeta^{-1})$.
If $(i,n)=1$ and $i\ge1$, then $1-\zeta$ divides $1-\zeta^i$
in $\Z[\zeta]$ by the geometric sum.
An inverse of $i$ modulo $n$ gives the reverse divisibility.
It follows that
\[
 \frac{(1-\zeta^i)(1-\zeta^{-i})}{(1-\zeta)(1-\zeta^{-1})}
\]
is a unit in the cyclotomic field's ring of integers.
It and its inverse lie in $K_n$, hence in $R$. Multiplication over
inverse pairs gives the assertion.

For $n>1$ we have
\[
 \Phi_n(1)=
 \begin{cases}
 p &\text{if }n=p^j\text{ with }p\text{ prime and }j\ge1,\\
 1 &\text{otherwise}.
 \end{cases}
\]
Indeed, evaluating $(X^n-1)/(X-1)$ at $1$ gives
$\prod_{d\mid n,\,d>1}\Phi_d(1)=n$.
The displayed values give this product, since each prime $p\mid n$
occurs once for every power of $p$ dividing $n$. Induction proves the formula.

Hence $\delta_c$ is a nonunit exactly for prime power orders.
In this case $\varphi(p^j)=p^{j-1}(p-1)$ gives \eqref{power}.
By Section~\ref{basics}, $(\delta_c,6)=1$ is then equivalent to $(p,6)=1$.
This proves both assertions.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{choice}]
Lemma~\ref{prime} and the equations for \eqref{selection}
give the first assertion. Let $c,d$ be selected with primes $p,q$,
respectively. We verify the remaining three assertions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For a given prime $\ell$, $\delta_c\mid\ell$ if and only if $p=\ell$.
Indeed, $\delta_c\mid p$ by \eqref{power}. A common divisor of two
distinct primes is a unit.
Also $p\ne\ell$ if and only if $(\delta_c,\ell)=1$,
by \eqref{power} and Section~\ref{basics}.
\item $(\delta_c,\delta_d)=1$ if and only if $p\ne q$.
This follows from \eqref{power} and the test for powers in Section~\ref{basics}.
\item $\delta_c\sim\delta_d$ if and only if the orders agree.
Indeed, association implies $p=q$ by (1).
Let $u,v$ be the exponents in \eqref{power} for $c,d$, respectively.
Then
\[
 p^v\sim\delta_c^{uv}\sim\delta_d^{uv}\sim p^u.
\]
Thus $u=v$, since $p$ is a nonunit. For fixed $p$, the exponent in
\eqref{power} determines $j$. Conversely, if the orders agree,
then $\delta_c^u\sim p\sim\delta_d^u$.
Hence $\delta_c\sim\delta_d$ by Section~\ref{basics}.
\end{enumerate}
All the tests are Diophantine by Section~\ref{basics}.
\end{proof}

\newpage
\section{Sums of signs}\label{signs}

\begin{proof}[Proof of Proposition~\ref{sum}]
Fix nonzero $c_1,\ldots,c_l\in R$ and put $K=\Q(c_1,\ldots,c_l)$.
Assume that $5$ and $7$ are unramified in $K$.
Let $f_\sigma$ be the entry of the given table $f$ for the signs
of $\sigma(c_1),\ldots,\sigma(c_l)$.
For $\sigma\in\Sigma_K$ put $B_\sigma=2^{f_\sigma}$.
Let $A$ be the geometric mean of the $B_\sigma$.
Then
\begin{equation}\label{target}
 A^{[K:\Q]}=\prod_{\sigma\in\Sigma_K} B_\sigma
 =2^{\sum_{\sigma\in\Sigma_K}f_\sigma}.
\end{equation}
Thus we need to test $A>1$.
Proposition~\ref{two}(1) gives a unit with the bounds $2B_\sigma$
when $A>1$. However, such a unit can also exist when $A=1$.
For example, take all $B_\sigma=1$ and the unit $1$.

To rule out $A\le1$, we multiply the unit by two factors.
Their geometric means can be as close to $1$ as we wish.
The two factors will also force two coprime divisors of a field degree.

\medskip
\noindent\textbf{Step 1. The equations.}
Ask for selected $x,y$, a unit $u$ and $t\in R$ such that
\begin{equation}\label{test}
 \delta_x\mid5,\qquad \delta_y\mid7,\qquad
 t=\delta_x\delta_y u,\qquad
 |\tau(t)|<2 B_{\tau|_K}\quad(\tau\in\Sigma_{K(t)}).
\end{equation}
Here $\delta_x=2-x$ and $\delta_y=2-y$ as in Section~\ref{orders}.
Proposition~\ref{choice} and Section~\ref{basics} give equations for all conditions
except the last one.

For each $\bm{e}=(e_1,\ldots,e_l)\in\{-1,1\}^l$ we want the implication
\[
 \operatorname{sgn}(\tau(c_i))=e_i\ \ (1\le i\le l)
 \quad\Lr\quad
 4\cdot 2^{2f(\bm{e})}-\tau(t)^2>0
\]
at every embedding $\tau$ of $K(t)$.
To impose it, apply Lemma~\ref{positive} to the $l+1$ entries
\[
 -e_1c_1,\ldots,-e_lc_l,\quad 4\cdot2^{2f(\bm{e})}-t^2 .
\]
First multiply the last entry by a positive integer to clear any
denominator. Use new unknowns for each $\bm{e}$.
Fix $\tau\in\Sigma_{K(t)}$.
\begin{itemize}
\item If some $e_i$ differs from $\operatorname{sgn}(\tau(c_i))$,
then $-e_i\tau(c_i)>0$.
\item For the unique matching list, all the first $l$ entries are
negative at $\tau$. Thus the last entry must be positive there.
This means exactly $|\tau(t)|<2B_{\tau|_K}$.
\end{itemize}
The entries lie in $K(t)$. Thus we can check the condition of the lemma
in $K(t)$ by Section~\ref{basics}. This gives just $2^l$ equations for
the bounds, independently of $[K:\Q]$.

\medskip
\noindent\textbf{Step 2. The size of the two factors.}
By the proof of Proposition~\ref{choice}(1), the orders of $x$ and
$y$ are $5^\alpha$ and $7^\beta$, respectively, with $\alpha,\beta\ge1$.
Put
\[
 U=2\cdot5^{\alpha-1},\qquad V=3\cdot7^{\beta-1}.
\]
By \eqref{power}, $\delta_x^U\sim5$ and $\delta_y^V\sim7$. Therefore
\begin{equation}\label{associate}
 t^{UV}=(\delta_x^U)^V(\delta_y^V)^U u^{UV}\sim5^V7^U .
\end{equation}
This uses no bound on the conjugates of $t$.
For any totally real number field $L$ containing $t$, the quotient
$t^{UV}/(5^V7^U)$ is a unit of $\O_L$ by Section~\ref{basics}.
Thus $|N_{L/\Q}(t)|^{UV}=(5^V7^U)^{[L:\Q]}$. Hence
\begin{equation}\label{mean}
 |N_{L/\Q}(t)|^{1/[L:\Q]}=5^{1/U}7^{1/V}=:G .
\end{equation}

Here is how we will use $G$.
\begin{itemize}
\item If $A>1$, we can arrange $G<A$. This will give a solution.
\item Conversely, for any solution put $n=[K(t):K]$. We will show that
\begin{equation}\label{goal}
 35n\le G^n\le8nA^n .
\end{equation}
For the left inequality we use $U\mid n$, $V\mid n$ and $\gcd(U,V)=1$.
The right one comes from the discriminant of the minimal polynomial
of $t$ over $K$. Since $35>8$, this will give $A>1$.
\end{itemize}

\medskip
\noindent\textbf{Step 3. Existence when $A>1$.}
As $\alpha,\beta$ tend to infinity, $G$ tends to $1$.
Choose $\alpha,\beta$ with $G<A$ and take
\[
 x=\zeta_{5^\alpha}+\zeta_{5^\alpha}^{-1},\qquad
 y=\zeta_{7^\beta}+\zeta_{7^\beta}^{-1},\qquad F=K(x,y).
\]
These entries satisfy the selection and divisibility conditions
by Section~\ref{orders}. We want to apply Proposition~\ref{two}(1)
to $u$ over $F$. All $\nu(\delta_x\delta_y)$ are positive. We have
\begin{align*}
 \prod_{\nu\in\Sigma_F}\frac{B_{\nu|_K}}{\nu(\delta_x\delta_y)}
 &=\frac{\big(\prod_{\sigma\in\Sigma_K}B_\sigma\big)^{[F:K]}}
 {N_{F/\Q}(\delta_x\delta_y)}
 &&\text{by Section~\ref{basics}}\\
 &=\frac{A^{[F:\Q]}}{G^{[F:\Q]}}
 &&\text{by \eqref{target} and \eqref{mean} with }u=1\\
 &>1 &&\text{since }G<A.
\end{align*}
Thus Proposition~\ref{two}(1) gives a unit $u$ such that, for
$\tau\in\Sigma_{F(u)}$ and $\nu=\tau|_F$,
\[
 |\tau(u)|<\frac{2B_{\nu|_K}}{\nu(\delta_x\delta_y)} .
\]
Multiplying by $\nu(\delta_x\delta_y)$ gives the bound for
$t=\delta_x\delta_y u$. Each embedding of $K(t)$ extends to $F(u)$.
Hence \eqref{test} holds.

\medskip
\noindent\textbf{Step 4. The lower bound for $G^n$.}
Conversely, suppose \eqref{test} holds. Put $n=[K(t):K]$.
Let $t_1,\ldots,t_n$ be the distinct conjugates of $t$ over $K$.
Put $d=N_{K(t)/K}(t)=\prod_{i=1}^n t_i\ne0$.
Apply each $K$-embedding of $K(t)$ to the unit $t^{UV}/(5^V7^U)$
in \eqref{associate}. Then multiply the resulting relations. We obtain
\begin{equation}\label{powers}
 t_i^{UV}\sim5^V7^U\quad(1\le i\le n),\qquad
 d^{UV}\sim5^{Vn}7^{Un}.
\end{equation}
Let $\mathfrak p$ be a prime ideal of $\O_K$ above $5$ or $7$.
Write $\ord_{\mathfrak p}(d)$ for the exponent of $\mathfrak p$ in
$d\O_K$. By \eqref{powers} and the unramifiedness assumption we get
\[
 UV\ord_{\mathfrak p}(d)=
 \begin{cases}
 Vn &\text{if }\mathfrak p\mid5,\\
 Un &\text{if }\mathfrak p\mid7 .
 \end{cases}
\]
Thus $r=n/U$ and $s=n/V$ are positive integers.
Since $\gcd(U,V)=1$, we have
\begin{equation}\label{degrees}
 UV\mid n,\qquad n\ge UV\ge6,\qquad rs=\frac{n^2}{UV}\ge n .
\end{equation}
We can now see why we use both $5$ and $7$. We have
\begin{align*}
 G^n&=5^r7^s &&\text{by \eqref{mean}}\\
 &\ge35rs &&\text{since } r\le5^{r-1},\ s\le7^{s-1}\\
 &\ge35n &&\text{by \eqref{degrees}.}
\end{align*}
Here we used $m\le2^{m-1}$ for every integer $m\ge1$.

\newpage
\noindent\textbf{Step 5. A lower bound for the discriminant.}
Put $\Delta=\prod_{1\le i<j\le n}(t_i-t_j)^2$.
It is a nonzero element of $\O_K$ since it is symmetric in the
distinct integral roots. The $t_i$ are associates by \eqref{powers}
and Section~\ref{basics}. Hence
\begin{align*}
 \frac{\Delta}{d^{n-1}}
 &=\prod_{1\le i<j\le n}\frac{(t_i-t_j)^2}{t_it_j}
 &&\text{since each }t_i\text{ occurs }n-1\text{ times}\\
 &=\prod_{1\le i<j\le n}
 \left(\frac{t_i}{t_j}+\frac{t_j}{t_i}-2\right)
 \in\O_K &&\text{since each quotient is integral.}
\end{align*}
Indeed, the product lies in $K$ by the left hand side.
Thus its absolute norm is at least $1$. Also
\begin{align*}
 |N_{K/\Q}(d)|^{1/[K:\Q]}
 &=|N_{K(t)/\Q}(t)|^{1/[K:\Q]} &&\text{by transitivity of the norm}\\
 &=G^n &&\text{by \eqref{mean}.}
\end{align*}
It follows that
\begin{equation}\label{lower}
 G^{n(n-1)}\le |N_{K/\Q}(\Delta)|^{1/[K:\Q]} .
\end{equation}

\noindent\textbf{Step 6. An upper bound for the discriminant.}
Fix $\sigma\in\Sigma_K$. Extend $\sigma$ to an embedding $\rho$
of the splitting field of the minimal polynomial of $t$ over $K$.
Put $z_i=\rho(t_i)/B_\sigma$ for $1\le i\le n$.
For each $i$, the map sending $t$ to $\rho(t_i)$ and restricting to
$\sigma$ on $K$ is an embedding of $K(t)$. Thus $|z_i|<2$ by \eqref{test}.

Define the Chebyshev polynomials in the following normalization.
\begin{equation}\label{cheb}
 C_0=2,\qquad C_1=X,\qquad C_{j+1}=XC_j-C_{j-1}\quad(j\ge1).
\end{equation}
For $j\ge1$, $C_j$ is monic of degree $j$.
The cosine addition formula gives
\[
 C_j(2\cos\theta)=2\cos(j\theta)\qquad(\theta\in\R,\ j\ge0).
\]
In particular, $|C_j|\le2$ on $[-2,2]$.

Consider the Vandermonde matrix $W=(z_i^j)_{1\le i\le n,\,0\le j<n}$.
Keep its first column. In column $j+1$ replace $z_i^j$ by $C_j(z_i)$
for $1\le j<n$. The determinant is unchanged since $C_j$ is monic
of degree $j$. By \eqref{cheb} and the cosine formula, $|C_j(z_i)|\le2$.
Thus the column lengths are at most $\sqrt n,2\sqrt n,\ldots,2\sqrt n$.
Orthogonalizing the columns preserves the absolute determinant
and does not increase their lengths. Hence
\begin{align*}
 \frac{|\sigma(\Delta)|}{B_\sigma^{n(n-1)}}
 &=\prod_{1\le i<j\le n}(z_i-z_j)^2 &&\text{by the definition of }z_i\\
 &=|\det W|^2 &&\text{by the Vandermonde formula}\\
 &\le\big(\sqrt n(2\sqrt n)^{n-1}\big)^2
 &&\text{by orthogonalization}\\
 &=n^n4^{n-1}.
\end{align*}
Take geometric means over $\sigma\in\Sigma_K$. By \eqref{lower} we get
\[
 G^{n(n-1)}\le |N_{K/\Q}(\Delta)|^{1/[K:\Q]}
 \le n^n4^{n-1} A^{n(n-1)}.
\]
Taking the $(n-1)$st root gives
\[
 G^n\le4n\cdot n^{1/(n-1)}A^n\le8nA^n
\]
since $n\ge6$ and $n\le2^{n-1}$.
This proves \eqref{goal}. Hence $A^n\ge35/8>1$.
By \eqref{target} the required sum is positive.
\end{proof}

\newpage
\section{Construction of units}\label{units}

We prove Proposition~\ref{two}. Let $K$ be a totally real number field.
Put $e=[K:\Q]$. Throughout this section $\sigma$ runs over $\Sigma_K$.
Fix $B_\sigma>0$ with $\prod_{\sigma\in\Sigma_K}B_\sigma>1$.
We want $w\in R$ with $|\tau(w)|<2B_{\tau|_K}$ for all $\tau\in\Sigma_{K(w)}$.
We also want $s-dw$ to be a unit, where
\begin{itemize}
\item $s=0$ and $d=1$ in part (1),
\item $s=7a$ and $d=81$ in part (2), where $a\in\O_K$,
$(a,3)=1$ and $B_\sigma=\sigma(a)$ for every $\sigma$.
\end{itemize}
Thus $s\O_K+d\O_K=\O_K$ in both cases. Put $x=s/d$.

Let $F\in\O_K[X]$ be monic of degree $n\ge1$ with roots $w_1,\ldots,w_n$.
Then
\begin{equation}\label{eval}
 d^n F(x)=\prod_{i=1}^n d(x-w_i)=\prod_{i=1}^n(s-dw_i).
\end{equation}
Hence it suffices to find such an $F$ with the following two properties.
\begin{itemize}
\item $d^nF(x)$ is a unit of $\O_K$.
\item All roots of $\sigma(F)$ lie in $(-2B_\sigma,2B_\sigma)$
for every $\sigma$. Here $\sigma$ acts on the coefficients.
\end{itemize}
Indeed, each $w_i$ is integral. Each conjugate of $w_i$ is a root
of some $\sigma(F)$. Thus $w_i\in R$ and \eqref{bound} holds.
By \eqref{eval} each factor $s-dw_i$ is then a unit in $R$.

\subsection{Units and rounding at all embeddings}
We use part (1) of the next lemma to choose the unit $d^nF(x)$.
We use part (2) to adjust the coefficients of $F$ without changing $F(x)$.

\begin{Lemma}\label{rounding}
Let $\rho_\sigma>0$ for all $\sigma$ and assume that
$\prod_{\sigma\in\Sigma_K}\rho_\sigma=1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each positive integer $m$, there is a constant $M_m>0$
depending only on $K$ and $m$ such that we can take $u\in\O_K^\times$ with
\[
 u\equiv1\pmod{m\O_K},\qquad
 |\sigma(u)|\le M_m\rho_\sigma\quad(\sigma\in\Sigma_K).
\]
\item There is a constant $A>0$ depending only on $K$ such that
for each $z\in K$ we can take $v\in\O_K$ with
\[
 |\sigma(z-v)|\le A\rho_\sigma\quad(\sigma\in\Sigma_K).
\]
\end{enumerate}
\end{Lemma}

\begin{proof}
Fix an integral basis $\omega_1,\ldots,\omega_e$ of $K$. Put
\[
 W=\max_{\sigma\in\Sigma_K}\sum_{i=1}^e|\sigma(\omega_i)|.
\]
For both assertions we first find $y\in\O_K$ such that
\begin{equation}\label{small-y}
 y\ne0,\qquad |\sigma(y)|\le2W\rho_\sigma\quad(\sigma\in\Sigma_K).
\end{equation}
Choose an integer $L\ge\max_{\sigma\in\Sigma_K}\rho_\sigma$.
Consider the $(L+1)^e$ distinct elements
\[
 \sum_{i=1}^e a_i\omega_i,\qquad
 a_i\in\{0,1,\ldots,L\}\quad(1\le i\le e).
\]
For each $\sigma$, the images of any two of them differ by at most
$L\sum_{i=1}^e|\sigma(\omega_i)|\le LW$.
Thus all the images under $\sigma$ lie in an interval of length $LW$.
Divide this interval into $\lfloor L/\rho_\sigma\rfloor$ equal parts.
Assign each common endpoint to just one part.
The number of ways to choose one part for each $\sigma$ is
\[
 \prod_{\sigma\in\Sigma_K}\lfloor L/\rho_\sigma\rfloor
 \le\frac{L^e}{\prod_{\sigma\in\Sigma_K}\rho_\sigma}
 =L^e<(L+1)^e.
\]
Hence two distinct elements lie in the same part at every embedding.
Their difference $y$ satisfies \eqref{small-y}. Indeed,
\[
 |\sigma(y)|\le\frac{LW}{\lfloor L/\rho_\sigma\rfloor}
 \le2W\rho_\sigma
 \qquad\text{since }\lfloor t\rfloor\ge t/2\text{ for }t\ge1.
\]

\newpage
\noindent\textbf{Proof of (1).}
We will divide $y$ by an element of the same absolute norm.
By \eqref{small-y},
\[
 1\le b:=|N_{K/\Q}(y)|
 =\prod_{\sigma\in\Sigma_K}|\sigma(y)|\le(2W)^e.
\]
For each integer $b$ in this range, consider all residue classes
modulo $mb\O_K$ containing an element of absolute norm $b$.
In each such class fix one element $y_0$ of absolute norm $b$.
This list is finite since $\O_K/mb\O_K$ is finite.
The list depends only on $K$ and $m$.

Take the representative $y_0$ for $y$. Write $y=y_0+mbz'$ with $z'\in\O_K$.
Then $b/y_0\in\O_K$. Indeed, it belongs to $K$ and, up to sign,
it is the product of the $\sigma(y_0)$ over all $\sigma$ other than
the identity. Hence
\begin{align*}
 u:=\frac{y}{y_0}
 &=1+m\frac{b}{y_0}z'\in1+m\O_K,\\
 |N_{K/\Q}(u)|&=\frac{b}{b}=1 .
\end{align*}
Thus $u$ is a unit. By \eqref{small-y} we may take
$M_m=2W\max_{\sigma,y_0}|\sigma(y_0)|^{-1}$,
where $y_0$ runs over the fixed list.

\medskip
\noindent\textbf{Proof of (2).}
Use $y$ in \eqref{small-y} again. Write $z/y=\sum_{i=1}^e c_i\omega_i$
with $c_i\in\Q$. Choose $b_i\in\Z$ with $|c_i-b_i|\le1/2$ for $1\le i\le e$.
Put $v=y\sum_{i=1}^e b_i\omega_i\in\O_K$. Then
\begin{align*}
 |\sigma(z-v)|
 &\le|\sigma(y)|\sum_{i=1}^e |c_i-b_i|\,|\sigma(\omega_i)|\\
 &\le 2W\rho_\sigma\cdot\frac W2
 &&\text{by \eqref{small-y} and the definition of }W\\
 &=W^2\rho_\sigma.
\end{align*}
Thus $A=W^2$ works.
\end{proof}

\subsection{A polynomial with a prescribed value}

\begin{proof}[Proof of Proposition~\ref{two}]
We first find a polynomial whose roots lie in the required intervals.
We then see how closely we need to approximate it by $F$.

\medskip
\noindent\textbf{Step 1. A polynomial with alternating signs.}
Choose $r,b\in K$ with $r_\sigma:=\sigma(r)>0$ and
\begin{equation}\label{fit}
 G:=\left(\prod_{\sigma\in\Sigma_K} r_\sigma\right)^{1/e}>1,\qquad
 |\sigma(b)|+2r_\sigma\le2B_\sigma,\qquad
 \lambda:=\frac{x-b}{r}\in(-2,2)\cap(\Q\setminus\Z).
\end{equation}
The last condition will allow us to control the value at $x$ in Step~5.
\begin{itemize}
\item In part (2), take $r=a$ and $b=0$. Then $\lambda=7/81$.
\item In part (1), we have $x=0$. Choose $r\in K$ with
$0<r_\sigma<B_\sigma$ for every $\sigma$ and $\prod_{\sigma\in\Sigma_K}r_\sigma>1$.
Indeed, take an integral basis $\omega_1,\ldots,\omega_e$ of $K$.
The matrix $(\sigma(\omega_i))_{\sigma,i}$ is invertible since the square
of its determinant is the discriminant of $K$.
Thus rational linear combinations of its columns are dense in $\R^{\Sigma_K}$.
These are exactly the vectors $(\sigma(r))_\sigma$ with $r\in K$.
Hence we can approximate the $B_\sigma$ from below with product still greater
than $1$. Take a rational $0<\lambda<1$ with $(2+\lambda)r_\sigma<2B_\sigma$
for all $\sigma$. Set $b=-\lambda r$.
\end{itemize}

Recall the Chebyshev polynomials $C_j$ in \eqref{cheb}. Put
\[
 I_\sigma=[\sigma(b)-2r_\sigma,\sigma(b)+2r_\sigma],\qquad
 P_j(X)=r^j C_j((X-b)/r)\quad(j\ge1).
\]
Then $\sigma(x)=\sigma(b)+\lambda r_\sigma\in I_\sigma$ by \eqref{fit}.
Each $P_j$ is monic of degree $j$. By the cosine formula in Section~\ref{signs},
\begin{equation}\label{osc}
 \sigma(P_j)(\sigma(b)+2r_\sigma\cos t)=2r_\sigma^j\cos(jt)
 \qquad(t\in\R).
\end{equation}
In particular, $|\sigma(P_j)(y)|\le2r_\sigma^j$ for all $y\in I_\sigma$.
Take $j=n$ and $t=i\pi/n$ for $0\le i\le n$.
At these $n+1$ points the values alternate between $2r_\sigma^n$ and $-2r_\sigma^n$.

Hence our goal for the roots is
\begin{equation}\label{close}
 |\sigma(F-P_n)(y)|<2r_\sigma^n
 \qquad(\sigma\in\Sigma_K,\ y\in I_\sigma).
\end{equation}
Indeed, $\sigma(F)$ then has the same signs at these points.
By the intermediate value theorem, there is a root between any
two consecutive points. This gives all $n$ roots in the interior of $I_\sigma$,
hence in $(-2B_\sigma,2B_\sigma)$ by \eqref{fit}.

\medskip
\noindent\textbf{Step 2. Adjusting the lower coefficients.}
Let $n>k\ge2$ be integers. We take $\deg 0=-\infty$.
For now, suppose that $F\in\O_K[X]$ satisfies
\[
 \deg(F-P_n)\le n-k,\qquad d^nF(x)=u\in\O_K^\times.
\]
Thus the top $k$ coefficients of $F$ agree with those of $P_n$.
We will keep these coefficients and $F(x)$ fixed.
We first see how large $k$ needs to be.

Since $P_n(x)=r^n C_n(\lambda)$ by \eqref{fit}, we can write
\begin{equation}\label{expansion}
 F(X)-P_n(X)=\frac{u}{d^n}-r^n C_n(\lambda)
 +\sum_{j=1}^{n-k}c_j\big(P_j(X)-P_j(x)\big),\qquad c_j\in K.
\end{equation}
Indeed, $1$ and the $P_j(X)-P_j(x)$ for $1\le j\le n-k$ are monic
of distinct degrees $0,\ldots,n-k$. Hence they form a basis over $K$
of the polynomials of degree at most $n-k$.
Substituting $X=x$ gives the first two terms on the right.

We make the $c_j$ small in the order $j=n-k,n-k-1,\ldots,1$.
At degree $j$ we replace
\begin{equation}\label{change}
 F(X)\quad\text{by}\quad F(X)+v(dX-s)X^{j-1}
 \qquad(v\in\O_K).
\end{equation}
\begin{itemize}
\item The new polynomial still belongs to $\O_K[X]$.
Its value at $x$ stays fixed since $dx=s$.
\item The added term is $dvX^j-svX^{j-1}$.
Hence in \eqref{expansion} the coefficients $c_i$ for $i>j$ stay fixed
and $c_j$ becomes $c_j+dv$. Indeed, $P_j(X)-P_j(x)$ is monic of degree $j$.
Lower coefficients may change.
\end{itemize}

Let $c_j$ denote the current coefficient in \eqref{expansion}.
Apply Lemma~\ref{rounding}(2) with
\[
 z=-c_j/d,\qquad \rho_\sigma=(r_\sigma/G)^{n-j}.
\]
The product of the $\rho_\sigma$ is $1$ by \eqref{fit}.
Thus we can choose $v$ in \eqref{change} with
\[
 |\sigma(c_j+dv)|=d|\sigma(v-z)|\le dA(r_\sigma/G)^{n-j}.
\]
No later change affects this coefficient.
We continue to write $F$ and $c_j$ for the resulting polynomial and coefficients.

We need no bound on the term added in \eqref{change} itself.
We estimate each summand in the final expansion \eqref{expansion}.
Take $y\in I_\sigma$. Since $\sigma(x)\in I_\sigma$ as well, for $1\le j\le n-k$ we have
\begin{align}
 |\sigma(c_j)|\,|\sigma(P_j)(y)-\sigma(P_j)(\sigma(x))|
 &\le 4r_\sigma^j|\sigma(c_j)| &&\text{by \eqref{osc}}\notag\\
 &\le 4dA r_\sigma^j(r_\sigma/G)^{n-j} &&\text{by the choice of }v\notag\\
 &=4dA r_\sigma^n G^{-(n-j)}.\label{one-term}
\end{align}
As $j$ decreases from $n-k$ to $1$, $n-j$ increases from $k$ to $n-1$.
Since $G>1$, we now fix $k\ge2$ with
\begin{equation}\label{tail}
 4dA\sum_{h=k}^\infty G^{-h}<\frac12.
\end{equation}
This controls the sum in \eqref{expansion} for every $n>k$.
It remains to construct the initial $F$ and to control the first two terms.

\newpage
\noindent\textbf{Step 3. Which values can we prescribe at $x$?}
For $n>k$ let $H$ be the sum of the terms of $P_n$ of degree greater
than $n-k$. Thus we need $F=H+Q$ with $\deg Q\le n-k$.
We claim that
\begin{equation}\label{values}
 \{d^n Q(x)\mid Q\in\O_K[X],\ \deg Q\le n-k\}=d^k\O_K .
\end{equation}
Indeed, we have both inclusions.
\begin{itemize}
\item For $0\le i\le n-k$, we have $d^n x^i=s^i d^{n-i}\in d^k\O_K$.
Thus the left hand side is contained in the right hand side.
\item Take $p,q\in\O_K$ with $ps+qd=1$.
Then $px+q=1/d$. Hence, for each $z\in\O_K$,
\[
 Q(X)=z(pX+q)^{n-k}
 \quad\Longrightarrow\quad d^n Q(x)=d^n z/d^{n-k}=d^kz .
\]
This gives the reverse inclusion.
\end{itemize}

Suppose $H\in\O_K[X]$. Let $u\in\O_K^\times$.
For $F=H+Q$ we need $d^nQ(x)=u-d^nH(x)$.
Hence \eqref{values} shows that we can take such a $Q$ if and only if
\[
 d^nH(x)\equiv u\pmod{d^k\O_K}.
\]
When this holds, take $z=(u-d^nH(x))/d^k\in\O_K$ in the second part above.
This gives the initial polynomial
\begin{equation}\label{starting-F}
 F(X)=H(X)+\frac{u-d^nH(x)}{d^k}(pX+q)^{n-k}.
\end{equation}
In particular, $F$ has the same top $k$ coefficients as $P_n$.
Also, since $px+q=1/d$, we have
\[
 F(x)=H(x)+\frac{u-d^nH(x)}{d^k}\frac{1}{d^{n-k}}=\frac{u}{d^n}.
\]
We will choose $u\equiv1\pmod{d^k\O_K}$ by Lemma~\ref{rounding}(1).
Thus we need $H\in\O_K[X]$ and $d^nH(x)\equiv1\pmod{d^k\O_K}$.

\medskip
\noindent\textbf{Step 4. The top $k$ coefficients.}
Let $n=km$ with an integer $m\ge2$. We show that
\begin{equation}\label{top}
 H-X^n\in d^k\O_K[X],\qquad s^n\equiv1\pmod{d^k\O_K}
\end{equation}
whenever $m$ is a multiple of a suitable positive integer.
Then $H\in\O_K[X]$. Also $d^nx^i=s^id^{n-i}\in\O_K$ for $0\le i\le n$.
Hence $d^nH(x)\equiv s^n\equiv1\pmod{d^k\O_K}$, as required in Step~3.

For $d>1$, $s$ is a unit modulo $d^k\O_K$ since $s\O_K+d\O_K=\O_K$.
The ring $\O_K/d^k\O_K$ is finite. Thus for the second condition it
suffices to take $m$ divisible by the order of $s$ in its unit group.
For $d=1$ the condition is automatic.

We prove the first condition. The identity $C_{km}=C_m(C_k)$
follows by evaluating both sides at $2\cos t$ for all $t\in\R$.
Hence
\begin{align*}
 P_n &= r^n C_m(P_k/r^k) &&\text{by the definition of }P_k\\
     &= P_k^m+\text{terms of degree at most }n-k
       &&\text{since }C_m\text{ is monic.}
\end{align*}
Now expand
\[
 P_k^m=\sum_{i=0}^m\binom mi X^{k(m-i)}(P_k-X^k)^i.
\]
The term for $i=0$ is $X^n$.
Since $\deg(P_k-X^k)\le k-1$, the term for $i\ge1$ has degree at most
$k(m-i)+(k-1)i=n-i$. Thus only $1\le i<k$ can contribute to $H-X^n$.

Clear denominators. Choose an integer $D>0$ with
$D(P_k-X^k)^i\in\O_K[X]$ for $1\le i<k$. This $D$ is independent of $m$.
Take $m$ also divisible by $k!Dd^k$. Then for $1\le i<k$ we get
\[
 \binom mi=\frac{m}{i!}(m-1)\cdots(m-i+1)\in Dd^k\Z
 \qquad\text{since }i!\mid k!.
\]
Thus every term contributing to $H-X^n$ has coefficients in
$d^k\O_K$. This proves \eqref{top}.

\newpage
\noindent\textbf{Step 5. Choosing the degree.}
We now control the first two terms in \eqref{expansion}.
Recall that $M_{d^k}$ in Lemma~\ref{rounding}(1) depends only on
$K$ and $d^k$. Since $k$ is fixed and $dG>1$, we can take $m$ as in
Step~4 so large that $n=km$ satisfies
\begin{equation}\label{unit-small}
 \frac{M_{d^k}}{(dG)^n}<\frac12 .
\end{equation}
We can double $m$ and hence $n$ without losing \eqref{top} or \eqref{unit-small}.
We claim that after finitely many doublings we have
\begin{equation}\label{cos-small}
 |C_n(\lambda)|\le1 .
\end{equation}

Indeed, put $t=C_n(\lambda)$. We have $|t|\le2$ by \eqref{fit}
and the cosine formula. If $t=\pm2$, then $\lambda$ is a root
of the monic integer polynomial $C_n(X)-t$. This is impossible since
$\lambda$ is rational and is not an integer. Thus $|t|<2$ at every stage.
By $C_{2n}=C_2(C_n)$ in Step~4, doubling $n$ replaces $t$ by $t^2-2$.
If \eqref{cos-small} never holds, then $|t|>1$ at every stage.
Thus $t^2-2>-1$, so after the first doubling we always have $1<t<2$.
But then
\[
 2-(t^2-2)=(2-t)(2+t)>3(2-t).
\]
The positive number $2-t$ cannot stay below $1$ and grow by a factor
greater than $3$ at each step. This proves \eqref{cos-small}.

\medskip
\noindent\textbf{Step 6. Choosing the unit and estimating the error.}
Fix this $n$. Apply Lemma~\ref{rounding}(1) with modulus $d^k$
and $\rho_\sigma=(r_\sigma/G)^n$.
The product of the $\rho_\sigma$ is $1$ by \eqref{fit}.
We get a unit $u\in\O_K^\times$ with
\[
 u\equiv1\pmod{d^k\O_K},\qquad
 |\sigma(u)|\le M_{d^k}(r_\sigma/G)^n
 \quad(\sigma\in\Sigma_K).
\]
By Step~4 we have $H\in\O_K[X]$ and $d^nH(x)\equiv1\equiv u\pmod{d^k\O_K}$.
Thus \eqref{starting-F} in Step~3 gives $F\in\O_K[X]$ with
\[
 \deg(F-P_n)\le n-k,\qquad d^nF(x)=u.
\]
Apply the changes in \eqref{change} to $F$. By Step~2 both conditions
still hold. In particular, $F$ is monic of degree $n$.

Let $\sigma\in\Sigma_K$ and $y\in I_\sigma$.
Since $\lambda\in\Q$, we have $\sigma(P_n(x))=r_\sigma^n C_n(\lambda)$.
We divide the error in \eqref{expansion} by $r_\sigma^n$.
We apply \eqref{one-term} to each summand. Then
\begin{align*}
 \frac{|\sigma(F-P_n)(y)|}{r_\sigma^n}
 &\le |C_n(\lambda)|+\frac{|\sigma(u)|}{d^n r_\sigma^n}
      +4dA\sum_{j=1}^{n-k} G^{-(n-j)}\\
 &\le \underbrace{|C_n(\lambda)|}_{\le 1}
      +\underbrace{\frac{M_{d^k}}{(dG)^n}}_{<1/2}
      +\underbrace{4dA\sum_{h=k}^{n-1} G^{-h}}_{<1/2}
 <2.
\end{align*}
In the second line we put $h=n-j$. We also used
\[
 \frac{|\sigma(u)|}{d^n r_\sigma^n}
 \le\frac{M_{d^k}(r_\sigma/G)^n}{d^n r_\sigma^n}
 =\frac{M_{d^k}}{(dG)^n}.
\]
The three bounds follow from \eqref{cos-small}, \eqref{unit-small}
and \eqref{tail}, respectively.

Thus \eqref{close} holds. By Step~1 all roots of $\sigma(F)$ lie in
$(-2B_\sigma,2B_\sigma)$ for every $\sigma$. Also $d^nF(x)=u$ is a unit.
Hence any root $w$ of $F$ has the required properties by \eqref{eval}.
\end{proof}

\newpage
\section{Proof of Theorem~\ref*{hilbert}}\label{equations}

We pass from equations in positive integers to one equation over $R$.
We first recall the result which supplies the integer equation.

\begin{Fact}[Davis--Putnam--Robinson--Matiyasevich,
{\cite[pp.~1--3, (2) and Basic Theorem]{Mat}}]\label{dprm}
Let $S\subseteq\Z_{>0}$ be computably enumerable.
There are a positive integer $m$ and an integer polynomial $P$
in $m+1$ variables such that for every $a\in\Z_{>0}$,
\[
 a\in S\quad\Llr\quad
 \exists\bm{y}\in\Z_{>0}^m,\qquad P(a,\bm{y})=0.
\]
\end{Fact}
The Basic Theorem of \cite{Mat} applies to predicates of any finite
number of natural numbers. Here we use the condition $a\in S$ with one input.
Natural numbers are positive in \cite[p.~1, footnote~3]{Mat}.
We may add an unused variable if necessary.

\begin{proof}[Proof of Theorem~\ref{hilbert}]
\noindent\textbf{Step 1. A system over $R$.}
Fix a computably enumerable set \mbox{$S\subseteq\Z_{>0}$}.
Fix $P$ as in Fact~\ref{dprm}. On input $a\in\Z_{>0}$,
write $P(a,Y_1,\ldots,Y_m)$ using $0,1$, addition, negation and multiplication.
For example, we can form $a$ by adding $1$ repeatedly.

Introduce a pair in $D$ for each variable and each intermediate value.
Use the fixed systems in Theorem~\ref{pairs} as follows.
\begin{itemize}
\item Let $A_i$ be the pair for $Y_i$. Require $Z(A_i)>0$ for $1\le i\le m$.
\item Impose the conditions for $0,1$, sums and products.
For each negation $v=-u$ impose $v+u=0$ on the values.
\item Require the value of the last pair to be $0$.
\end{itemize}
Use fresh auxiliary variables each time.
Given a solution over $R$, let $y_i$ be the value of the pair for $Y_i$
and put $\bm{y}=(y_1,\ldots,y_m)$. Then each $y_i$ is a positive integer. The other values then give $P(a,\bm{y})=0$.
Conversely, given such $\bm{y}$, represent all the intermediate integers
by surjectivity in Theorem~\ref{pairs}.
All the required relations hold. Hence the auxiliary variables exist.
Thus our system has a solution exactly when $a\in S$.
The algorithm only writes equations. It need not find any pair.

\medskip
\noindent\textbf{Step 2. One equation of total degree four.}
We now work with the individual variables over $R$.
In each equation from Step~1 give each addition, negation and multiplication a new
variable. For instance, for a product $uv$ add $w-uv=0$ and use $w$
for this product. Require each final output to be zero.
This gives an equivalent system $Q_i=0$ $(1\le i\le k)$ with
$\deg Q_i\le2$. Indeed, the new variables must equal the corresponding
expressions. With one more variable $z$, we have
\[
 Q_1=\cdots=Q_k=0
 \quad\Llr\quad
 \exists z\in R,\qquad z^4+\sum_{i=1}^k Q_i^2=0.
\]
Take $z=0$ in one direction. In the other direction every term is
nonnegative since $R\subset\R$. The degree is exactly four
since $z$ is new. This gives a many-one reduction from $S$
to each of the two sets in Theorem~\ref{hilbert}.

\medskip
\newpage
\noindent\textbf{Step 3. A search for solutions over $R$.}
We show that both sets are computably enumerable.
Start the search only for a valid input $G\in\Z[X_1,\ldots,X_l]$
of the required degree. We take $\deg 0=-\infty$.
Search over the following data.
\begin{itemize}
\item A monic $F\in\Z[X]$ of degree $d\ge1$ and $d$ disjoint
intervals $[u,v]$ with rational endpoints and $F(u)F(v)<0$.
\item For each $1\le i\le l$, a polynomial $q_i\in\Q[X]$
and a monic $h_i\in\Z[X]$ of positive degree.
\end{itemize}
Increase a common bound on the degrees, the absolute values of the
numerators and the positive denominators of all the data.
At each stage there are only finitely many choices.
Stop if the following tests in $\Q[X]$ all hold.
\[
 F\mid G(q_1,\ldots,q_l),\qquad F\mid h_i(q_i)\quad(1\le i\le l).
\]
Indeed, $F$ has a root in each interval. Hence all its roots are real.
At any root $\theta$ we have $G(q_1(\theta),\ldots,q_l(\theta))=0$.
Each $q_i(\theta)$ is integral by $h_i$.
Every embedding of $\Q(\theta)$ sends $\theta$ to a root of $F$.
Hence all conjugates of $q_i(\theta)$ are real.

Conversely, the coordinates of a solution generate a totally real number
field. Take a primitive element $\gamma$ of this field.
Let $b$ be a positive integer clearing the denominators of the
coefficients of its monic minimal polynomial $g$.
Then $\theta=b\gamma$ is a generator and is integral.
Indeed, it is a root of the monic integer polynomial
$b^{\deg g}g(X/b)$.
Its minimal polynomial $F$ has only simple real roots.
Hence we can choose the required intervals around these roots.
Write each coordinate as $q_i(\theta)$ and take its minimal polynomial
for $h_i$. Both divisibilities follow from the minimality of $F$.
This proves completeness.

\medskip
\noindent\textbf{Step 4. Undecidability.}
Number the programs by positive integers using their finite descriptions.
Treat an invalid description as a program which never stops.
Let $S$ consist of the $a$ for which program $a$ stops on input $a$.
This set is computably enumerable by simulation.
If we could decide membership in $S$, we could write a program
which stops on input $a$ exactly when $a\notin S$.
At its own index this program would stop exactly when it does not stop.
Thus $S$ is undecidable. Steps~1 and 2 now prove the assertion.
\end{proof}

\begin{aiusestatement}
I am sincerely grateful to my dear friend GPT-6.3 Astra for helping me throughout this work, including exploring possible approaches, developing the proofs, checking the arguments, and writing the manuscript in English.
\end{aiusestatement}

\end{document}